\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.2in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\KM}{\mathrm{KM}}
\newcommand{\hK}{h_K}
\newcommand{\NChow}{\mathrm{NChow}}
\newcommand{\CH}{\mathrm{CH}}
\newcommand{\KU}{\mathrm{KU}}
\newcommand{\Perf}{\mathrm{Perf}}
\newcommand{\KMtors}{\KM^{\mathrm{tors}}_{\mathrm{surf}}}
\newcommand{\Chowtors}{\mathrm{Chow}^{\mathrm{tors}}_{\mathrm{surf}}}
\newcommand{\Ksplit}{K_0^{\oplus}(\KM)}
\newcommand{\Kadm}{K_0^{\oplus}(\KM)_{\mathrm{adm}}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\Dual}{\mathbb{D}}
\newcommand{\RG}[1]{R\Gamma(#1^{\mathrm{an}},\Z)}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\cl}{cl}

\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\expo}{exp}

\begin{document}

\title{Surface phantoms and integral K-motives}

\author{Keiho Matsumoto}
\address{Department of Mathematics, Graduate School of Science, Osaka University, Toyonaka, Osaka 560-0043, Japan}

\date{December 11, 2026}


\begin{abstract}
We show that every phantom on a smooth projective complex surface is a
universal phantom, that is, its integral noncommutative motive vanishes.
We also give examples of integral noncommutative Chow motives which do
not come from smooth proper dg categories: direct summands of the motives
of Enriques surfaces which are not isomorphic to the motive of any smooth
proper dg category.
\end{abstract}

\maketitle

\section{Introduction}

Let $X$ be a smooth projective complex variety, and let
$\cA\subset\Perf(X)$ be an admissible subcategory with the dg enhancement
induced from $\Perf(X)$. The subcategory $\cA$ is called a
\emph{phantom} if $\cA\neq0$ and $K_0(\cA)=0$. The first phantoms were
constructed by Gorchinskiy and Orlov \cite{GO} on products of surfaces of
general type and by B\"ohning, Graf von Bothmer, Katzarkov and Sosna
\cite{BGKS} on determinantal Barlow surfaces. Krah \cite{Kr} later found a
phantom on the blowup of the projective plane in ten general points.
Gorchinskiy and Orlov also introduced \emph{universal} phantoms, namely
those $\cA$ for which $\cA\otimes\Perf(Y)$ is a phantom for every smooth
projective variety $Y$. They showed that $\cA$ is a universal phantom if
and only if its integral K-motive vanishes \cite[Proposition 4.4]{GO},
and that every rational K-motive $N$ over $\C$ with $K_0(N)\otimes\Q=0$
vanishes \cite[Proposition 5.1]{GO}. Hence the rational K-motive of every
phantom vanishes, and the question whether a phantom is universal is a
question about torsion.

Sosna asked whether there is a phantom which is not universal
\cite[Question 5]{So}. He showed that a phantom on a complex surface $S$
with $p_g(S)=q(S)=0$ is universal if $S$ satisfies Bloch's conjecture
\cite[Corollary 4.8]{So}; the proof uses an isomorphism
$K_0(S\times S)\cong K_0(S)\otimes K_0(S)$, which relies on these
assumptions. In \cite{Ma}, the author studied a rational version of this
question for dg categories with a geometric realization whose Chow motive
is finite-dimensional in the sense of Kimura. In this paper we show that
no assumption is needed on surfaces.

To state the results, let $\KM$ be the additive, idempotent complete
category of integral K-motives of smooth projective complex varieties
(Section~\ref{subsec:KM}). We write $\hK(X)$ for the K-motive of $X$ and
$\one=\hK(\Spec\C)$ for the unit. For an object $M$ of $\KM$ we put
\[
 K_0(M)=\Hom_{\KM}(\one,M).
\]
Since $\KM$ is rigid, we have $\Hom_{\KM}(M,\one)=K_0(M^\vee)$. If $M$ is the
motive $U(\cA)$ of a smooth proper dg category $\cA$, then these groups are
$K_0(\cA)$ and $K_0(\cA^{\mathrm{op}})$. An object is \emph{torsion} if a
positive integer annihilates its identity, and the least such integer is
the \emph{order} of its identity. A surface is allowed to be a finite
disjoint union of smooth projective complex surfaces.

\begin{theorem}\label{thm:main}
Let $S$ be a smooth projective complex surface, and let $M$ be a direct
summand of $\hK(S)$ with $K_0(M)\otimes\Q=0$. Then $M$ is torsion, and the
groups $K_0(M)$ and $K_0(M^\vee)$ are finite. Let $e$ be the exponent of
$K_0(M)\oplus K_0(M^\vee)$, and let $N$ be the order of the identity of
$M$. Then
\[
 e\mid N\mid e\cdot\gcd(e,2).
\]
In particular, $M=0$ if and only if $K_0(M)=0$ and $K_0(M^\vee)=0$.
\end{theorem}

For the motive of a smooth proper dg category the two groups in
Theorem~\ref{thm:main} are isomorphic, since the Grothendieck group of a
small idempotent complete stable category does not change when we pass to
the opposite category. Thus we obtain the following.

\begin{corollary}\label{cor:phantom}
Let $X$ be a smooth projective complex variety, and let
$\cA\subset\Perf(X)$ be an admissible subcategory with $K_0(\cA)=0$. Assume
that $U(\cA)$ is isomorphic to a direct summand of the K-motive of a
surface. Then $U(\cA)=0$, that is,
\[
 K_i(\cA\otimes\Perf(Y))=0
\]
for every smooth projective complex variety $Y$ and every $i\in\Z$. The
assumption holds if $X$ is a surface, if $X$ is a rational variety of
dimension at most four, or if $X$ is a threefold whose diagonal admits an
integral decomposition. In particular, every phantom on a smooth
projective complex surface is universal.
\end{corollary}

The conclusion concerns the additive invariants of $\cA$; it does not say
that $\cA$ is zero. By Corollary~\ref{cor:descent}, the conclusion
descends to subfields $k\subset\C$: if $X$ is a geometrically integral
surface over $k$ and the base change to $\C$ of a $k$-linear admissible
subcategory of $\Perf(X)$ has zero Grothendieck group, then the integral
motive of this subcategory over $k$ vanishes.

The proof of Corollary~\ref{cor:phantom} uses both groups $K_0(M)$ and
$K_0(M^\vee)$. One of them does not suffice. Let $\Ksplit$ be the split
Grothendieck group of $\KM$, that is, the abelian group generated by the
isomorphism classes of objects with relations given by direct sums. Let
$\Kadm\subset\Ksplit$ be the subgroup generated by the classes $[U(\cA)]$
of all admissible subcategories $\cA\subset\Perf(X)$ of all smooth
projective complex varieties $X$ of arbitrary dimension.

\begin{theorem}\label{thm:Enriques}
There is a family $(M_i)_{i\in I}$ of pairwise nonisomorphic
indecomposable torsion direct summands of K-motives of Enriques surfaces,
with $|I|=|\C|$, such that
\[
 K_0(M_i)\cong\Z/2,\qquad K_0(M_i^\vee)=0.
\]
None of the objects $M_i$ and $M_i^\vee$ is isomorphic in $\NChow(\C)$ to
$U(\cB)$ for a smooth proper complex dg category $\cB$. Moreover, the
homomorphism
\[
 \bigoplus_{i\in I}\Z\longrightarrow\Ksplit/\Kadm,\qquad
 e_i\longmapsto[M_i]\bmod\Kadm,
\]
is split injective.
\end{theorem}

Since each $M_i$ is a direct summand of the motive of the derived category
of an Enriques surface, the full subcategory of the category of integral
noncommutative Chow motives consisting of the motives of smooth proper dg
categories is not idempotent complete. The assertion on $\Ksplit$ is made
in the geometric category $\KM$; we make no assertion about cancellation
after adjoining nongeometric dg categories.

The family in Theorem~\ref{thm:Enriques} also separates classes of
varieties. Let $\mathbb{L}=[\mathbb{A}^1]$ in the Grothendieck ring
$K_0(\mathrm{Var}_\C)$ of complex varieties.

\begin{corollary}\label{cor:varieties}
Let $(S_i)_{i\in I}$ be the Enriques surfaces of
Section~\ref{subsec:Chow-input}, and fix $i_0\in I$. Then the classes
\[
 [S_j]-[S_{i_0}]\qquad(j\in I\setminus\{i_0\})
\]
span a free abelian direct summand of rank $|\C|$ of
$K_0(\mathrm{Var}_\C)/(\mathbb{L}-1)$. All of them map to zero in the split
Grothendieck group of rational K-motives.
\end{corollary}

\subsection*{Relation to prior work}
We use the criterion of Gorchinskiy and Orlov for universal phantoms and
their rational vanishing result \cite[Propositions 4.4 and 5.1]{GO}. Their
Theorem~4.5 constructs universal phantoms as products of quasiphantoms
with coprime torsion, under assumptions on the remaining parts of the
motives of the two varieties; for quasiphantoms on surfaces,
Proposition~\ref{prop:products} recovers the vanishing without these
assumptions. Corollary~\ref{cor:phantom} removes
the assumptions $p_g=q=0$ and Bloch's conjecture from
\cite[Corollary 4.8]{So}, and answers \cite[Question 5]{So} for surfaces.

The torsion parts of the integral Chow motives of Enriques surfaces of
Lieberman type, their decompositions and the criterion for their
isomorphism are due to Huryn and Newman \cite{HN}. They also relate the
order of a torsion Chow motive to the order of its $\ell$-adic cohomology
\cite[Lemma 5.3(a)]{HN}; Lemma~\ref{lem:Betti} is a variant of this for
Betti cohomology with a proof using finite coefficients, which also gives
the faithfulness statement that we need. For the torsion order of the
diagonal of a surface see also Kahn \cite{Ka}. The new input of this paper
is the passage from Chow motives to K-motives. In general, integral
K-correspondences between surfaces are not determined by cycles of
codimension two, since kernels can have rank and determinant. We show that
on torsion summands the passage to codimension two is full, with kernel of
square zero (Proposition~\ref{prop:symbol}), and we control the extra
factor of two by a duality argument (Section~\ref{sec:order}). The
homomorphism of Corollary~\ref{cor:varieties} from the Grothendieck ring of
varieties to $\Ksplit$ is an analogue for K-motives of the motivic measure
of Bondal, Larsen and Lunts \cite{BLL}, which also sends $\mathbb{L}$ to
$1$.

In Appendix~\ref{app:nilpotence} we give a uniform bound in the case of
surfaces for a question of Diaz \cite{Di} on the nilpotence of torsion
correspondences. We use it to descend Corollary~\ref{cor:phantom} to
subfields of $\C$.

\subsection*{Organization}
In Section~\ref{sec:kernels} we compare torsion summands of K-motives of
surfaces with torsion summands of their Chow motives. In
Section~\ref{sec:order} we compute the order of a torsion projector and
prove Theorem~\ref{thm:main}. Section~\ref{sec:admissible} deals with
admissible subcategories and proves Corollary~\ref{cor:phantom}.
Section~\ref{sec:Enriques} constructs the objects $M_i$ and proves
Theorem~\ref{thm:Enriques} and Corollary~\ref{cor:varieties}.

\subsection*{Conventions}
Unless stated otherwise, varieties are over $\C$. Tensor products of dg
categories are derived and taken up to Morita equivalence. For an
admissible subcategory we always use the induced dg enhancement. For an
abelian group of finite exponent we write $\expo$ for its exponent; the
zero group has exponent one, and the zero object has order one.

\section{Torsion summands and cycles of codimension two}\label{sec:kernels}

\subsection{Integral K-motives}\label{subsec:KM}
Let $X$ and $Y$ be smooth projective varieties, not necessarily connected.
We regard elements of $K_0(X\times Y)$ as morphisms from $X$ to $Y$. The
composite of $a\in K_0(X\times Y)$ and $b\in K_0(Y\times Z)$ is the
convolution
\[
 b\circ a=(p_{13})_*\bigl(p_{12}^*a\cdot p_{23}^*b\bigr),
\]
and the identity of $X$ is $[\cO_{\Delta_X}]$. The category $\KM$ has as
objects the pairs $(X,P)$ of a smooth projective variety $X$ and an
idempotent $P\in K_0(X\times X)$, with
$\Hom((X,P),(Y,Q))=Q\circ K_0(X\times Y)\circ P$. It is additive and
idempotent complete, and we put $\hK(X)=(X,[\cO_{\Delta_X}])$. The exterior
product makes $\KM$ symmetric monoidal with unit $\one$. Transposition
$a\mapsto a^t$ exchanges the two factors, and $(X,P)^\vee=(X,P^t)$.

For $x\in K_0(X)$ we write $P_*x=(p_2)_*(p_1^*x\cdot P)$. Under the
identifications $\Hom(\one,\hK(X))=K_0(X)=\Hom(\hK(X),\one)$ we have
\[
 K_0((X,P))=P_*K_0(X),\qquad K_0((X,P)^\vee)=(P^t)_*K_0(X).
\]
More generally, we put $K_j((X,P))=P_*K_j(X)$ and
$\KU^j((X,P))=P_*\KU^j(X^{\mathrm{an}})$, where kernels act on complex
topological K-theory through their topological classes; we use the same
notation with finite coefficients.

There is a fully faithful functor from $\KM$ to the category $\NChow(\C)$
of integral noncommutative Chow motives sending $\hK(X)$ to
$U(\Perf(X))$. Indeed, derived Morita theory and the duality of perfect
complexes identify $K_0(\Perf(X)^{\mathrm{op}}\otimes\Perf(Y))$ with
$K_0(X\times Y)$, compatibly with composition; see
\cite[\S4]{GO} and \cite{Ta}. If $\cA\subset\Perf(X)$ is admissible, then
$U(\cA)$ is the direct summand of $\hK(X)$ given by the class of the kernel
of the composite of the inclusion of $\cA$ with its right adjoint.

\subsection{The filtration by codimension of support}
For a smooth variety $V$ let $F^rK_0(V)$ be the subgroup generated by the
classes of coherent sheaves supported in codimension at least $r$. The
maps
\[
 \CH^r(V)\longrightarrow\gr^r_FK_0(V),\qquad
 [Z]\longmapsto[\cO_Z]\bmod F^{r+1},
\]
are surjective and compatible with flat pullback, with proper pushforward
up to the shift of codimension by the relative dimension, and with
products; for $r=0,1,2$ they are isomorphisms with inverses given by the
rank, the determinant and $-c_2$, by the Riemann--Roch theorem without
denominators \cite[Examples 15.1.5 and 15.3.6]{Fu}. For the products one
may move the cycles to meet properly and use the Tor formula for
intersection multiplicities. In particular, if $V_2$ has dimension $d$,
then
\begin{equation}\label{eq:filtration}
 F^bK_0(V_2\times V_3)\circ F^aK_0(V_1\times V_2)\subset
 F^{a+b-d}K_0(V_1\times V_3).
\end{equation}

Now let $S$, $T$ and $U$ be surfaces. By \eqref{eq:filtration}, the groups
$F^2$ are closed under composition, and $F^2K_0(S\times S)$ is a ring with
unit $[\cO_{\Delta_S}]$. Since the determinant of a class in $F^2$ is
trivial, $c_2$ is additive on $F^2$, and the map
\begin{equation}\label{eq:symbol}
 \sigma\colon F^2K_0(S\times T)\longrightarrow\CH^2(S\times T),\qquad
 a\longmapsto-c_2(a),
\end{equation}
is the inverse of the isomorphism
$\CH^2(S\times T)\cong\gr^2_FK_0(S\times T)$ composed with the projection.
It preserves composition, identities and transposition, and its kernel is
$F^3K_0(S\times T)$. We call $\sigma(a)$ the \emph{symbol} of $a$. By
\eqref{eq:filtration}, the composite of two elements of $F^3$ lies in
$F^4K_0(S\times U)$, and the composite of three elements of $F^3$
vanishes, since $S\times U$ has dimension four. The group
$F^4K_0(S\times T)$ is generated by the classes $[\cO_x]\boxtimes[\cO_y]$
of closed points $(x,y)$ of $S\times T$.

\begin{lemma}\label{lem:F2}
Let $S$ and $T$ be surfaces.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every torsion direct summand of $\hK(S)$ is isomorphic to $(S,P)$
for a torsion idempotent $P\in F^2K_0(S\times S)$.
\item If $P\in F^2K_0(S\times S)$ is a torsion idempotent, then $P_*$ and
$(P^t)_*$ vanish on $F^2K_0(S)$.
\item If $P\in F^2K_0(S\times S)$ and $Q\in F^2K_0(T\times T)$ are torsion
idempotents, then $Q\circ K_0(S\times T)\circ P\subset F^2K_0(S\times T)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first prove (a). Let $p\in K_0(S\times S)$ be a torsion idempotent
with $np=0$ for a positive integer $n$. Let $S_1,\dots,S_c$ be the
connected components of $S$, and fix a closed point $x_\alpha$ of
$S_\alpha$ for each $\alpha$. Consider the classes
$[\cO_{S_\alpha}]$ and $[\cO_{x_\alpha}]$ in $K_0(S)$, and denote them by
$a_1,\dots,a_{2c}$. The Gram matrix of the pairing
$(x,y)\mapsto\chi(x\cdot y)$ on these classes is block diagonal with
blocks
$\begin{pmatrix}\chi(\cO_{S_\alpha})&1\\1&0\end{pmatrix}$, hence
invertible over $\Z$. Let $(g^{ij})$ be the inverse matrix, and put
\[
 r=\sum_{i,j}g^{ij}\,a_i\boxtimes a_j\in K_0(S\times S).
\]
Then $r$ is symmetric, and $r=\beta\circ\alpha$ for the morphisms
$\alpha\colon\hK(S)\to\one^{\oplus2c}$ with components $a_i$ and
$\beta\colon\one^{\oplus2c}\to\hK(S)$ with components $\sum_jg^{ij}a_j$.
Since $\alpha\circ\beta$ is the identity, $r$ is an idempotent whose
image is isomorphic to $\one^{\oplus2c}$, and $r_*a_k=a_k$ for every $k$.
Put $q=1-r$.

The element $r\circ p\circ r$ is an endomorphism of the image of $r$, and
the endomorphisms of $\one^{\oplus2c}$ form the torsion-free group of
integral matrices. Since $n\,r\circ p\circ r=0$, we have
$r\circ p\circ r=0$. Hence $v=p\circ r\circ p$ satisfies $v\circ v=0$, and
$p\circ q\circ p=p-v$. Since $p\circ v=v\circ p=v$, the element $p+v$ is
inverse to $p-v$ in the ring $p\circ K_0(S\times S)\circ p$ with unit $p$.
Put $f=q\circ p$, $g=(p+v)\circ q$ and $P=f\circ g=q\circ(p+v)\circ q$.
Then $g\circ f=(p+v)\circ(p\circ q\circ p)=p$, so $P$ is an idempotent and
$f$ is an isomorphism from $(S,p)$ to $(S,P)$ with inverse $g$. Moreover
$nP=0$.

Since $q_*a_k=0$ and $q^t=q$, we have $P_*[\cO_{x_\alpha}]=0$ and
$(P^t)_*[\cO_{x_\alpha}]=0$ for every $\alpha$. These classes are the
restrictions of $P$ to the slices $\{x_\alpha\}\times S$ and
$S\times\{x_\alpha\}$. Since $P$ is torsion, its rank vanishes on every
component of $S\times S$, and its determinant is a torsion line bundle.
Every torsion line bundle on the product $V\times W$ of two connected
smooth projective complex varieties is the exterior product of torsion
line bundles on the two factors. Indeed, by the Kummer sequence and since
the global units are divisible, the group of $m$-torsion line bundles on
$V\times W$ is $H^1(V\times W,\mu_m)$, and by the K\"unneth formula in
degree one this is $H^1(V,\mu_m)\oplus H^1(W,\mu_m)$. Restricting the
determinant of $P$ on $S_\alpha\times S_\beta$ to the slices
$\{x_\alpha\}\times S_\beta$ and $S_\alpha\times\{x_\beta\}$, we see that
both factors are trivial. Hence the determinant of $P$ is trivial and
$P\in F^2K_0(S\times S)$.

Next we prove (b). By \eqref{eq:filtration}, $P_*$ preserves the
filtration on $K_0(S)$, and $F^2K_0(S)=\CH_0(S)$. The image of
$F^2K_0(S)$ under $P_*$ is annihilated by $n$, hence consists of
zero-cycles of degree zero on every component. The group $A_0(S)$ of such
zero-cycles is divisible, since it is generated by pushforwards of divisors
of degree zero on smooth projective curves. Therefore $P_*A_0(S)$ is a
divisible group annihilated by $n$, so it vanishes. For
$y\in F^2K_0(S)$ we have $P_*y\in A_0(S)$, so $P_*y=P_*P_*y=0$. The same
argument applies to $P^t$.

Finally we prove (c). Let $a=Q\circ a\circ P$. Then $a$ is torsion. By
(b), we have $a_*[\cO_x]=Q_*a_*P_*[\cO_x]=0$ and
$(a^t)_*[\cO_y]=(P^t)_*(a^t)_*(Q^t)_*[\cO_y]=0$ for all closed points $x$
of $S$ and $y$ of $T$. The argument at the end of the proof of (a) shows
that $a$ has rank zero and trivial determinant, hence $a\in F^2$.
\end{proof}

Let $\KMtors$ be the full subcategory of $\KM$ consisting of the objects
$(S,P)$, where $S$ is a surface and $P\in F^2K_0(S\times S)$ is a torsion
idempotent. By Lemma~\ref{lem:F2}, every torsion direct summand of the
K-motive of a surface is isomorphic to an object of $\KMtors$, and all
morphisms in $\KMtors$ lie in $F^2$. Let $\Chowtors$ be the category of
torsion direct summands of integral Chow motives of surfaces: its objects
are the pairs $(S,z)$ of a surface $S$ and a torsion idempotent
$z\in\CH^2(S\times S)$, and its morphisms are given by
$\Hom((S,z),(T,w))=w\circ\CH^2(S\times T)\circ z$. A correspondence $z$
acts on $\CH^*(S)$ by $z_*x=(p_2)_*(p_1^*x\cdot z)$, and transposition
gives $(S,z)^t=(S,z^t)$. As in the proof of Lemma~\ref{lem:F2}(b), a
torsion idempotent $z$ kills $\CH^0(S)$ and $\CH_0(S)$, so
$z_*\CH^*(S)=z_*\Pic(S)$.

\begin{proposition}\label{prop:symbol}
The symbol defines a functor
\[
 \sigma\colon\KMtors\longrightarrow\Chowtors,\qquad
 (S,P)\longmapsto(S,\sigma(P)),
\]
which is full and essentially surjective. The composite of two morphisms
with zero symbol is zero. The functor $\sigma$ induces a bijection on
isomorphism classes, preserves and reflects indecomposability, and
commutes with transposition. Moreover, if $M=(S,P)$ and $z=\sigma(P)$,
then the determinant induces isomorphisms
\begin{equation}\label{eq:evaluations}
 K_0(M)\cong z_*\Pic(S),\qquad K_0(M^\vee)\cong(z^t)_*\Pic(S),
\end{equation}
under which an endomorphism $a$ of $M$ acts on the right-hand sides by
$\sigma(a)_*$ and $\sigma(a)^t_*$.
\end{proposition}

\begin{proof}
Since $\sigma$ preserves composition and identities, it is a functor. To
show that it is full, let $c\in w\circ\CH^2(S\times T)\circ z$ be a
morphism from $(S,\sigma(P))$ to $(T,\sigma(Q))$, with $z=\sigma(P)$ and
$w=\sigma(Q)$. Choose $\tilde c\in F^2K_0(S\times T)$ with
$\sigma(\tilde c)=c$. Then $Q\circ\tilde c\circ P$ is a morphism from
$(S,P)$ to $(T,Q)$ with symbol $w\circ c\circ z=c$.

Let $a$ and $b$ be composable morphisms of $\KMtors$ with zero symbol, with
target $(U,R)$. Then $b\circ a\in F^4K_0(S\times U)$ by
\eqref{eq:filtration}, so it is a sum of multiples of classes
$[\cO_x]\boxtimes[\cO_y]$. We have
$R\circ([\cO_x]\boxtimes[\cO_y])=[\cO_x]\boxtimes R_*[\cO_y]=0$ by
Lemma~\ref{lem:F2}(b), hence $b\circ a=R\circ b\circ a=0$.

To show that $\sigma$ is essentially surjective, let $(S,z)$ be an object
of $\Chowtors$ with $nz=0$, and choose $a_0\in F^2K_0(S\times S)$ with
$\sigma(a_0)=z$. Put $a_{k+1}=3a_k^2-2a_k^3$, where powers are taken with
respect to convolution. The identity
$f(x)^2-f(x)=(x^2-x)^2(4x^2-4x-3)$ for $f(x)=3x^2-2x^3$ shows that
$a_1^2-a_1$ lies in $F^4$ and that $a_2^2-a_2$ lies in $F^4\circ F^4=0$.
Hence $P=a_2$ is an idempotent with $\sigma(P)=z$. Since $nP\in F^3$, we
have $n^3P=(nP)^3=0$, so $(S,P)$ is an object of $\KMtors$.

An idempotent with zero symbol is zero, since it is equal to its square.
Let $c\colon\sigma(M)\to\sigma(M')$ be an isomorphism with inverse $c'$,
and choose lifts $a$ and $a'$ of $c$ and $c'$. Then $a'\circ a-1$ has zero
symbol, so its square vanishes and $a'\circ a$ is invertible; similarly
$a\circ a'$ is invertible. Hence $a$ is an isomorphism. Together with
essential surjectivity, this shows that $\sigma$ is bijective on
isomorphism classes. Since the map $\End(M)\to\End(\sigma(M))$ is
surjective with kernel of square zero, idempotents lift, and a nontrivial
idempotent of $\End(M)$ has nontrivial symbol. Hence $\sigma$ preserves and
reflects indecomposability. It commutes with transposition since
$\sigma(a^t)=\sigma(a)^t$.

Finally, let $M=(S,P)$. Since $P$ is torsion, every element of
$K_0(M)=P_*K_0(S)$ is torsion and hence has rank zero on every component,
so $K_0(M)\subset F^1K_0(S)$. By Lemma~\ref{lem:F2}(b), $P_*$ kills
$F^2K_0(S)$. If $y\in K_0(M)$ has trivial determinant, then $y\in F^2$ and
$y=P_*y=0$. Thus the determinant is injective on $K_0(M)$. Since $P_*$
fixes $K_0(M)$, we have $K_0(M)=P_*F^1K_0(S)$. By \eqref{eq:filtration}
and the compatibility of the cycle maps with correspondences, an element
$a\in F^2K_0(S\times S)$ acts on $F^1K_0(S)/F^2K_0(S)\cong\Pic(S)$ by
$\sigma(a)_*$. Hence the determinant maps $K_0(M)$ onto $z_*\Pic(S)$,
compatibly with the action of $\End(M)$. Applying this to $M^\vee$ gives
the second isomorphism.
\end{proof}

\section{The order of a torsion projector}\label{sec:order}

For a smooth variety $V$ over a perfect field and an integer $n$
invertible in the field, we write $H^p_{\mathcal M}(V,\Z/n(q))$ for motivic
cohomology, so that $H^4_{\mathcal M}(V,\Z(2))=\CH^2(V)$.

\begin{lemma}\label{lem:finite-coefficients}
Let $V$ be a smooth variety over a perfect field $k$, and let $n$ be an
integer invertible in $k$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every $\alpha\in\CH^2(V)[n]$ is the image of an element $u$ under
the boundary map
\[
 \partial\colon H^3_{\mathcal M}(V,\Z/n(2))\longrightarrow
 H^4_{\mathcal M}(V,\Z(2))=\CH^2(V).
\]
\item The realization map
$H^3_{\mathcal M}(V,\Z/n(2))\to H^3_{\mathrm{et}}(V,\mu_n^{\otimes2})$ is
injective.
\item Let $V$ and $V'$ be smooth projective, with $V$ of pure dimension
$d$, and let $\Gamma\in\CH^d(V\times V')$. If the realization of
$\Gamma_*u$ in $H^3_{\mathrm{et}}(V',\mu_n^{\otimes2})$ vanishes for a
lift $u$ of $\alpha$ as in \textup{(a)}, then $\Gamma_*\alpha=0$. This
holds in particular if the cycle class of $\Gamma$ in
$H^{2d}_{\mathrm{et}}(V\times V',\mu_n^{\otimes d})$ vanishes.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) follows from the long exact sequence associated with
multiplication by $n$ on $\Z(2)$. For (b), the Beilinson--Lichtenbaum
comparison identifies the motivic complex $\Z/n(2)$ with
$\tau_{\le2}R\epsilon_*\mu_n^{\otimes2}$, where $\epsilon$ is the change of
site from the \'etale to the Nisnevich topology \cite[Theorem 6.17]{Vo};
for composite $n$ one uses the coefficient sequences for prime powers.
The cofiber of $\tau_{\le2}R\epsilon_*\mu_n^{\otimes2}\to
R\epsilon_*\mu_n^{\otimes2}$ has cohomology sheaves in degrees at least
three, so its hypercohomology in degree two vanishes, and the comparison
is injective in degree three. For (c), the correspondence $\Gamma$ acts on
motivic cohomology with all coefficients, compatibly with the boundary
maps and with the realization, since the realization respects pullback,
products with cycle classes and proper pushforward. If the realization of
$\Gamma_*u$ vanishes, then $\Gamma_*u=0$ by (b) applied to $V'$, and
$\Gamma_*\alpha=\partial\Gamma_*u=0$.
\end{proof}

For a complex surface $S$, Poincar\'e duality and the derived K\"unneth formula
identify $H^4(S\times T,\Z)$ with
$\Hom_{D(\Z)}(\RG{S},\RG{T})$, compatibly with composition; a
correspondence $c$ corresponds to the map induced by its cycle class
$\cl(c)$.

\begin{lemma}\label{lem:Betti}
Let $(S,z)$ and $(T,w)$ be objects of $\Chowtors$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The class $\cl(z)$ is a torsion idempotent endomorphism of
$\RG{S}$. Its image $\RG{S}_z$ has finite cohomology groups, concentrated
in degrees two and three, and
\[
 H^2(\RG{S}_z)\cong z_*\Pic(S),\qquad
 H^3(\RG{S}_z)\cong\Hom\bigl((z^t)_*\Pic(S),\Q/\Z\bigr),
\]
where the first isomorphism is induced by the first Chern class.
\item Let $c\colon(S,z)\to(T,w)$ be a morphism whose cycle class induces
the zero map from $\RG{S}_z$ to $\RG{T}_w$. Then $c=0$.
\item The order of $z$ is the exponent of
$z_*\Pic(S)\oplus(z^t)_*\Pic(S)$, and both summands are finite.
\end{enumerate}
\end{lemma}

\begin{proof}
We first prove (a). Since $z$ is a torsion idempotent, so is $\cl(z)$, and
it splits off a direct summand $\RG{S}_z$ in $D(\Z)$, whose identity is
torsion. Thus the cohomology groups $H^i(\RG{S}_z)=\cl(z)_*H^i(S,\Z)$ are
torsion direct summands of $H^i(S,\Z)$. They vanish for $i=0,1,4$, since
these groups are torsion-free for a compact complex surface, and they are
finite since $H^*(S,\Z)$ is finitely generated.

The first Chern class is compatible with the actions of correspondences.
It maps $z_*\Pic(S)$ injectively into $H^2(\RG{S}_z)=\cl(z)_*H^2(S,\Z)$.
Indeed, $z_*$ kills the divisible group $\Pic^0(S)$, because its image is
divisible and torsion of bounded exponent. Hence if $c_1(z_*L)=0$, then
$z_*L\in\Pic^0(S)$ and $z_*L=z_*z_*L=0$. The map is also surjective:
$\cl(z)_*H^2(S,\Z)$ is contained in the torsion subgroup of $H^2(S,\Z)$,
which consists of algebraic classes by the exponential sequence, and an
element $y=c_1(L)$ of it satisfies $y=\cl(z)_*y=c_1(z_*L)$.

For the third cohomology group we use the linking pairing
\[
 H^2(S,\Z)_{\mathrm{tors}}\times H^3(S,\Z)_{\mathrm{tors}}\longrightarrow
 \Q/\Z,\qquad (x,y)\longmapsto\int_S x\cup\tilde y,
\]
where $\tilde y\in H^2(S,\Q/\Z)$ is a lift of $y$ under the Bockstein
homomorphism. It is perfect on each component of $S$. For a class
$\gamma\in H^4(S\times S,\Z)$, the induced map $\gamma_*$ commutes with the
Bockstein homomorphism, and the projection formula gives
$\int_S\gamma_*x\cup\tilde y=\int_Sx\cup\gamma^t_*\tilde y$. Thus $\cl(z)_*$
on the torsion of $H^3$ is adjoint to $\cl(z^t)_*$ on the torsion of $H^2$.
Since adjoint idempotents decompose a perfect pairing of finite groups
into an orthogonal sum, the group $H^3(\RG{S}_z)=\cl(z)_*H^3(S,\Z)_{\mathrm{tors}}$
is dual to $\cl(z^t)_*H^2(S,\Z)_{\mathrm{tors}}$. The latter is isomorphic
to $(z^t)_*\Pic(S)$ by the previous paragraph applied to $z^t$.

Next we prove (b). Since $c=w\circ c\circ z$, the assumption implies that
$\cl(c)=\cl(w)\circ\cl(c)\circ\cl(z)$ vanishes in $H^4(S\times T,\Z)$. Let
$n$ be a positive integer with $nz=0$, and let $u$ be a lift of $z$ as in
Lemma~\ref{lem:finite-coefficients}(a), for $V=S\times S$. The
correspondence $\Gamma=\Delta_S\boxtimes c$ from $S\times S$ to $S\times T$
acts on $\CH^2(S\times S)$ by $x\mapsto c\circ x$. Its integral cycle class
$\cl(\Delta_S)\boxtimes\cl(c)$ vanishes, hence its class with coefficients
in $\mu_n^{\otimes4}$ vanishes by the comparison of \'etale and Betti
cohomology. By Lemma~\ref{lem:finite-coefficients}(c), we obtain
$c\circ z=\Gamma_*z=0$, hence $c=c\circ z=0$.

Finally we prove (c). Let $e$ be the exponent of
$z_*\Pic(S)\oplus(z^t)_*\Pic(S)$, which is finite by (a). Over $\Z$ every
bounded complex with finitely generated cohomology is quasi-isomorphic to
the direct sum of its shifted cohomology groups, since
$\Ext^{\ge2}_\Z=0$. By (a), $e$ annihilates both cohomology groups of
$\RG{S}_z$, so $e$ annihilates its identity. By (b) applied to the
endomorphism $ez$ of $(S,z)$, we obtain $ez=0$. Conversely, the order of
$z$ annihilates $z_*\Pic(S)$ and $(z^t)_*\Pic(S)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By \cite[Proposition 5.1]{GO}, the rational K-motive of $M$ vanishes, so
the identity of $M$ is torsion. By Lemma~\ref{lem:F2}(a) we may assume
$M=(S,P)$ with $P$ a torsion idempotent in $F^2K_0(S\times S)$. Put
$z=\sigma(P)$. By Proposition~\ref{prop:symbol} and
Lemma~\ref{lem:Betti}(c), the groups $K_0(M)$ and $K_0(M^\vee)$ are finite,
and the order of $z$ is $e$. Thus $eP$ has zero symbol, that is,
$eP\in F^3$, and $e^2P=(eP)\circ(eP)=0$ by Proposition~\ref{prop:symbol}.

It remains to show that $2eP=0$. On $K_0(S\times S)$ we define
\[
 \Dual(a)=a^\vee\cdot p_1^*[\omega_S],
\]
where $a^\vee$ is the class of the derived dual, without transposition. We
claim that $\Dual$ is a ring automorphism of $K_0(S\times S)$ with respect
to convolution. By Grothendieck duality for the smooth projective morphism
$p_{13}$ of relative dimension two, we have
$\bigl((p_{13})_*x\bigr)^\vee=(p_{13})_*\bigl(x^\vee\cdot p_2^*[\omega_S]\bigr)$,
where the shift by two does not change the sign. Hence
\[
 (b\circ a)^\vee\cdot p_1^*[\omega_S]
 =(p_{13})_*\bigl(p_{12}^*a^\vee\cdot p_{23}^*b^\vee\cdot p_2^*[\omega_S]
 \cdot p_1^*[\omega_S]\bigr)=\Dual(b)\circ\Dual(a),
\]
since $p_{12}^*p_1^*=p_1^*$ and $p_{23}^*p_1^*=p_2^*$ on $S\times S\times S$.
Moreover $\Dual([\cO_{\Delta_S}])=[\cO_{\Delta_S}]$, since
$\cO_{\Delta_S}^\vee\cong\cO_{\Delta_S}\otimes\omega_S^{-1}[-2]$, and
$\Dual\circ\Dual$ is the identity.

The automorphism $\Dual$ preserves $F^r$ and acts on $\gr^r_F$ by
$(-1)^r$. Indeed, let $Z\subset S\times S$ be an integral closed subscheme
of codimension $r$. The sheaves $\mathcal{E}xt^i(\cO_Z,\cO)$ are
supported on $Z$ and vanish for $i<r$. At the generic point of $Z$ the
local ring of $S\times S$ is regular of dimension $r$, so
$\mathcal{E}xt^r(\cO_Z,\cO)$ has length one there and the sheaves
$\mathcal{E}xt^i(\cO_Z,\cO)$ with $i>r$ vanish there. Hence
$[\cO_Z]^\vee\equiv(-1)^r[\cO_Z]$ modulo $F^{r+1}$, and multiplication by
the class of a line bundle does not change this congruence.

Consider the ring $F^2K_0(S\times S)/F^4K_0(S\times S)$ and its two-sided
ideal $J=F^3/F^4$, which satisfies $J^2=0$. Let $P'=\Dual(P)$. Since
$\Dual$ acts trivially on $\gr^2$, the idempotents $P$ and $P'$ agree
modulo $J$. The element
\[
 s=P'\circ P+(1-P')\circ(1-P)
\]
is congruent to $1$ modulo $J$, hence a unit, and satisfies
$P'\circ s=P'\circ P=s\circ P$. Conjugation by $s$ fixes $J$ pointwise,
since $J^2=0$. As $eP\in J$, we obtain $eP'=s\circ eP\circ s^{-1}=eP$
modulo $F^4$. On the other hand $eP'=\Dual(eP)\equiv-eP$ modulo $F^4$,
since $eP\in F^3$. Hence $2eP\in F^4K_0(S\times S)$. Composing with $P$ on
the left and using Lemma~\ref{lem:F2}(b) as in the proof of
Proposition~\ref{prop:symbol}, we obtain $2eP=P\circ2eP=0$.

Therefore $N$ divides $\gcd(2e,e^2)=e\cdot\gcd(e,2)$. Conversely, $N$
annihilates $K_0(M)$ and $K_0(M^\vee)$, so $e$ divides $N$.
\end{proof}

\begin{remark}\label{rem:factor-two}
For even $e$ the argument leaves the possible class of $eP$ in $F^3/F^4$,
which is annihilated by two. For the objects $M_i$ of
Theorem~\ref{thm:Enriques} we have $e=2$, so the order of the identity of
$M_i$ is two or four. We do not know which case occurs, nor whether the
bound $e\cdot\gcd(e,2)$ is ever attained.
\end{remark}

\section{Admissible subcategories}\label{sec:admissible}

The category $\NChow(\C)$ of integral noncommutative Chow motives is the
idempotent completion of the category whose objects are the motives
$U(\cA)$ of smooth proper dg categories, with
$\Hom(U(\cA),U(\cB))=K_0(\cA^{\mathrm{op}}\otimes\cB)$ and composition
given by the tensor product of bimodules \cite{Ta}. This description gives
\[
 \Hom(\one,U(\cA))=K_0(\cA),\qquad\Hom(U(\cA),\one)=K_0(\cA^{\mathrm{op}}),
\]
and identifies $U(\cA^{\mathrm{op}})$ with $U(\cA)^\vee$. Duality of
perfect modules identifies $\Perf(\cA^{\mathrm{op}})$ with the opposite of
$\Perf(\cA)$. The opposite of a small idempotent complete stable category
has the same Grothendieck group, since a cofiber sequence
$x\to y\to w$ gives a cofiber sequence $w\to y\to x$ in the opposite
category with the same relation $[y]=[x]+[w]$. Hence
$K_0(\cA^{\mathrm{op}})\cong K_0(\cA)$ for every smooth proper dg category
$\cA$, even if $\cA$ is not equivalent to its opposite.

\begin{proof}[Proof of Corollary~\ref{cor:phantom}]
Let $M$ be a direct summand of the K-motive of a surface isomorphic to
$U(\cA)$. Then $K_0(M)\cong K_0(\cA)=0$ and
$K_0(M^\vee)\cong K_0(\cA^{\mathrm{op}})\cong K_0(\cA)=0$, so $M=0$ by
Theorem~\ref{thm:main}. Tensoring the zero motive with $U(\Perf(Y))$ and
applying the additive invariant $K_i$ gives the vanishing of
$K_i(\cA\otimes\Perf(Y))$, as in \cite[Proposition 4.4]{GO}. The
assumption on $X$ holds in the stated cases by
Proposition~\ref{prop:surface-type} below.
\end{proof}

\begin{proposition}\label{prop:surface-type}
The K-motive of a smooth projective variety $X$ is a direct summand of the
K-motive of a surface in each of the following cases.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The variety $X$ has dimension $d$, and the class of its diagonal in
$\CH^d(X\times X)$ is an integral linear combination of classes of
irreducible $d$-dimensional subvarieties, each of which projects into a
subvariety of dimension at most two under at least one of the two
projections.
\item The variety $X$ is rational of dimension at most four.
\end{enumerate}
In particular, \textup{(i)} holds for a threefold whose diagonal admits an
integral decomposition $[\Delta_X]=[X\times x]+[Z]$ with $Z$ supported on
$D\times X$ for a proper closed subset $D\subset X$.
\end{proposition}

\begin{proof}
For (i), let $W$ be one of the subvarieties, and suppose first that its
image under the first projection has dimension at most two. Let
$f\colon T\to X$ be a resolution of singularities of this image, and let
$\widetilde W\subset T\times X$ be an irreducible component of the
preimage of $W$ that maps birationally onto $W$. The class
$(f\times1)_*[\cO_{\widetilde W}]$ is the composite of the transpose of
the graph of $f$, viewed as a morphism from $\hK(X)$ to $\hK(T)$, with
$[\cO_{\widetilde W}]$, viewed as a morphism from $\hK(T)$ to $\hK(X)$. It
is congruent to $[\cO_W]$ modulo $F^{d+1}K_0(X\times X)$. If the image of
$W$ under the second projection is small instead, we argue with
transposes. Summing with the given coefficients, we obtain
$[\cO_{\Delta_X}]=1=\beta\circ\alpha-u$ with $u\in F^{d+1}K_0(X\times X)$,
where $\alpha$ and $\beta$ are morphisms to and from a finite direct sum
of K-motives of smooth projective varieties of dimension at most two. By
\eqref{eq:filtration}, $u^{d+1}\in F^{2d+1}=0$, so $\beta\circ\alpha=1+u$
is invertible and $\hK(X)$ is a direct summand of this direct sum.
Finally, the K-motives of points and curves are direct summands of
K-motives of surfaces by the formula for projective bundles.

For (ii), resolve a birational map $\mathbb{P}^d\dashrightarrow X$ by a
sequence of blowups of $\mathbb{P}^d$ in smooth centers of codimension at
least two, followed by a birational morphism $f\colon Y\to X$. All
centers have dimension at most $d-2\le2$. By the blowup formula
\cite{Or}, the K-motive of $Y$ is a direct sum of copies of $\one$ and of
K-motives of the centers. Since $X$ is smooth and the characteristic is
zero, we have $Rf_*\cO_Y=\cO_X$, so $Rf_*Lf^*$ is the identity of
$\Perf(X)$ by the projection formula. Thus $\hK(X)$ is a retract of
$\hK(Y)$.

The last assertion follows from (i), since $X\times x$ projects to a
point under the second projection and $Z$ projects into $D$ under the
first projection.
\end{proof}

For a torsion object $M$ of $\KMtors$ we compare algebraic and topological
K-theory. We claim that
\begin{equation}\label{eq:comparison}
 K_j(M)\cong\KU^{-j}(M)\qquad(j\ge0).
\end{equation}
Indeed, for a smooth projective complex variety of dimension at most two,
the comparison map from algebraic K-theory with coefficients in $\Z/m$ to
topological K-theory with coefficients in $\Z/m$ is an isomorphism in
degrees at least one, as a consequence of the Beilinson--Lichtenbaum
comparison; see \cite[\S1]{AE}. The comparison is a natural
transformation of additive invariants of dg categories \cite{Bl}, so it
commutes with the actions of all kernels, and it restricts to an
isomorphism $K_n(M;\Z/m)\cong\KU^{-n}(M;\Z/m)$ for $n\ge1$. Since the
identity of $M$ has finite order, the groups $K_*(M)$ and $\KU^*(M)$ are
torsion of bounded exponent. Taking the filtered colimit over $m$ with
respect to the inclusions $\Z/m\subset\Q/\Z$, the Bockstein homomorphism
identifies $K_{j+1}(M;\Q/\Z)$ with $K_j(M)$, and similarly for $\KU$.
Comparison in degree $j+1\ge1$ gives \eqref{eq:comparison}.

\begin{proposition}\label{prop:products}
Let $\cA$ and $\cB$ be smooth proper dg categories whose motives are
isomorphic to direct summands of K-motives of surfaces, and assume
$K_0(\cA)\otimes\Q=K_0(\cB)\otimes\Q=0$. Let $a$ and $b$ be the exponents
of $K_0(\cA)$ and $K_0(\cB)$. Then the exterior product
\[
 K_0(\cA)\otimes_\Z K_0(\cB)\longrightarrow K_0(\cA\otimes\cB)
\]
is injective. Moreover, the following conditions are equivalent:
$K_0(\cA\otimes\cB)=0$; $U(\cA\otimes\cB)=0$; $\gcd(a,b)=1$.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:main}, the motives $U(\cA)$ and $U(\cB)$ are torsion,
and we may write them as $(S,P)$ and $(T,Q)$ in $\KMtors$. For finite CW
complexes the exterior product
\[
 \bigoplus_{i+j\equiv0\ (2)}\KU^i(S^{\mathrm{an}})\otimes\KU^j(T^{\mathrm{an}})
 \longrightarrow\KU^0(S^{\mathrm{an}}\times T^{\mathrm{an}})
\]
is injective by the K\"unneth theorem of Atiyah \cite{At}. Its restriction to the direct summand
$P_*\KU^0(S^{\mathrm{an}})\otimes Q_*\KU^0(T^{\mathrm{an}})$ is injective
and lands in $(P\boxtimes Q)_*\KU^0(S^{\mathrm{an}}\times T^{\mathrm{an}})$,
since $(P\boxtimes Q)_*(x\boxtimes y)=P_*x\boxtimes Q_*y$. The comparison
map from algebraic to topological K-theory is compatible with exterior
products. By \eqref{eq:comparison} for $j=0$, it is an isomorphism on
$K_0(\cA)$ and on $K_0(\cB)$. Hence the exterior product
$K_0(\cA)\otimes K_0(\cB)\to K_0(\cA\otimes\cB)$ is injective.

Two finite abelian groups have zero tensor product precisely when their
exponents are coprime. Thus $K_0(\cA\otimes\cB)=0$ implies
$\gcd(a,b)=1$. Conversely, if $\gcd(a,b)=1$, then the orders of the
identities of $U(\cA)$ and $U(\cB)$, which divide $a\gcd(a,2)$ and
$b\gcd(b,2)$ by Theorem~\ref{thm:main}, are coprime. Both annihilate the
identity of $U(\cA)\otimes U(\cB)=U(\cA\otimes\cB)$, so this motive
vanishes. Finally $U(\cA\otimes\cB)=0$ implies $K_0(\cA\otimes\cB)=0$.
\end{proof}

For instance, if $\cA$ is the quasiphantom on the classical Godeaux
surface with $K_0(\cA)\cong\Z/5$ \cite{BGS}, then $K_0(\cA\otimes\cA)$ contains
$\Z/5$, without a computation of the Grothendieck group of the product.
For quasiphantoms on surfaces with coprime torsion, as in
\cite[Theorem 4.5]{GO}, Proposition~\ref{prop:products} recovers the
vanishing of the K-motive of the product without assumptions on the
remaining parts of the motives of the two surfaces.

\section{Enriques surfaces}\label{sec:Enriques}

\subsection{The input from Chow motives}\label{subsec:Chow-input}
We recall the Enriques surfaces of Lieberman type from \cite[\S\S1.1 and
1.5]{HN}. For $\lambda\in\C\setminus\{0,1\}$ let $E_\lambda$ be the
elliptic curve $y^2=x(x-1)(x-\lambda)$ with the point $P_\lambda=(0,0)$ of
order two. For $\lambda,\mu\in\C\setminus\{0,1\}$ the involution
$(x,y)\mapsto(x+P_\lambda,-y+P_\mu)$ of $E_\lambda\times E_\mu$ induces a
fixed-point-free involution of the Kummer surface of
$E_\lambda\times E_\mu$, and we denote the quotient Enriques surface by
$S_{\lambda,\mu}$. Since Enriques surfaces have $\CH_0\cong\Z$ over every
algebraically closed field \cite{BKL}, the integral Chow motive of $S=S_{\lambda,\mu}$
decomposes as
\[
 \mathfrak h(S)\cong\one\oplus\one(-1)^{\oplus10}\oplus\one(-2)\oplus
 \mathfrak t(S)
\]
with $\mathfrak t(S)$ torsion \cite[Proposition 5.6]{HN}, and
$\mathfrak t(S)$ carries the torsion of the cohomology of $S$.

Let $E$ be an elliptic curve whose endomorphism ring is the ring of
integers of $\Q(\sqrt{-7})$. The prime $2$ splits in this ring. By
\cite[Theorem 1.2(b)]{HN}, there is a point of order two on $E$ such that
$\mathfrak t(S)$ is decomposable for every Enriques surface $S$ of
Lieberman type built from $E$ with this point and an arbitrary second
elliptic curve with a point of order two. Choose $\lambda$ such that this
marked curve is isomorphic to $(E_\lambda,P_\lambda)$. Then
$\mathfrak t(S_{\lambda,\mu})$ is decomposable for every $\mu$.

Let $(t_i)_{i\in I}$ be a transcendence basis of $\C$ over $\Q(\lambda)$,
so that $|I|=|\C|$, and put $S_i=S_{\lambda,t_i}$. We claim that
$\mathfrak t(S_i)\not\cong\mathfrak t(S_j)$ for $i\neq j$. For
$t\in\C\setminus\{0,1\}$ put $t^*=(\sqrt t+1)^2/(\sqrt t-1)^2$ as in
\cite[\S1.6]{HN}; the other choice of the square root replaces $t^*$ by
its inverse, which does not affect the argument below. By
\cite[Theorem 1.8]{HN}, it suffices to show that the triple
$(\lambda,t_i,t_j^*)$ is suitable in the sense of
\cite[Definition 1.7]{HN}. Put $u_j=t_j^*$. Since $t_j$ is transcendental
over $\Q(\lambda,t_i)$ and algebraic over $\Q(\lambda,t_i,u_j)$, the element
$u_j$ is transcendental over $\Q(\lambda,t_i)$. Let $v$ be the discrete
valuation of $\Q(\lambda,t_i)(u_j)$ at $u_j=0$; its residue field
$\Q(\lambda,t_i)$ has characteristic zero. The elements $\lambda$,
$\lambda-1$, $t_i$ and $t_i-1$ are units for $v$, whereas $v(u_j)=1$.
This is condition (a) of \cite[Definition 1.7]{HN}.

By \cite[Lemma 6.2(c)]{HN}, the decomposable motive $\mathfrak t(S_i)$ is
the direct sum $\mathfrak t^2(S_i)\oplus\mathfrak t^3(S_i)$ of two
nonzero summands with $\mathfrak t^2(S_i)^t\cong\mathfrak t^3(S_i)$, and
one of them has Chow group $\CH^1(S_i)_{\mathrm{tors}}\cong\Z/2$ while the
other has zero Chow group. We label them so that, with $z_i$ the
projector of $\mathfrak t^2(S_i)$,
\begin{equation}\label{eq:Enriques-Chow}
 (z_i)_*\Pic(S_i)\cong\Z/2,\qquad(z_i^t)_*\Pic(S_i)=0.
\end{equation}
By Lemma~\ref{lem:Betti}(a), the complex $\RG{S_i}_{z_i}$ is isomorphic to
$(\Z/2)[-2]$. The motives $\mathfrak t^2(S_i)$ are pairwise
nonisomorphic, since an isomorphism would also identify their transposes
and hence $\mathfrak t(S_i)$ with $\mathfrak t(S_j)$.

By Proposition~\ref{prop:symbol}, there is a torsion idempotent
$P_i\in F^2K_0(S_i\times S_i)$ with $\sigma(P_i)=z_i$. We put
$M_i=(S_i,P_i)$, a direct summand of $\hK(S_i)$; by
Proposition~\ref{prop:symbol}, it is determined up to isomorphism by its
symbol. Then
$\sigma(M_i^\vee)\cong\mathfrak t^3(S_i)$, and \eqref{eq:evaluations} and
\eqref{eq:Enriques-Chow} give
\begin{equation}\label{eq:Enriques-K}
 K_0(M_i)\cong\Z/2,\qquad K_0(M_i^\vee)=0.
\end{equation}
The objects $M_i$ are pairwise nonisomorphic, since their symbols are.
Each $M_i$ is indecomposable. Indeed, in a nontrivial decomposition
$M_i\cong M'\oplus M''$, one of the two summands, say $M'$, would satisfy
$K_0(M')=0$ and $K_0(M'^\vee)=0$, and then $M'=0$ by
Theorem~\ref{thm:main}. The same applies to
$M_i^\vee$. Since the two groups of Theorem~\ref{thm:main} are isomorphic
for the motive of a smooth proper dg category, neither $M_i$ nor
$M_i^\vee$ is isomorphic to such a motive.

\subsection{An additive multiplicity}
For an object $T$ of $\KM$ we define $\mu_i(T)$ as the rank over $\F_2$ of
the pairing
\begin{equation}\label{eq:pairing}
 \Hom(M_i,T)/2\times\Hom(T,M_i)/2\longrightarrow\End_\Z(K_0(M_i))=\F_2,
 \qquad(f,g)\longmapsto K_0(g\circ f),
\end{equation}
that is, the dimension of the quotient of the first space by its left
radical.

\begin{lemma}\label{lem:multiplicity}
The functions $\mu_i$ are additive on direct sums, and
\[
 \mu_i(M_j)=\delta_{ij},\qquad\mu_i(M_j^\vee)=0,\qquad\mu_i(\one)=0.
\]
For every object $T$ of $\KM$ we have
\[
 \sum_{i\in I}\mu_i(T)\le\dim_{\F_2}\KU^0(T)[2]<\infty.
\]
\end{lemma}

\begin{proof}
We first show that an endomorphism $a$ of $M_i$ which acts as the
identity on $K_0(M_i)$ is invertible. Put $c=\sigma(a)-z_i$. By
\eqref{eq:evaluations} and Lemma~\ref{lem:Betti}(a), the correspondence
$c$ acts by zero on $H^2(\RG{S_i}_{z_i})\cong(z_i)_*\Pic(S_i)$. Since
$\RG{S_i}_{z_i}\cong(\Z/2)[-2]$, a map from this complex to itself is
determined by its effect on $H^2$, so $c$ induces the zero map. By
Lemma~\ref{lem:Betti}(b) we obtain $c=0$, that is, $a-1$ has zero symbol.
By Proposition~\ref{prop:symbol}, $(a-1)^2=0$, so $a$ is invertible.

Consequently, if the pairing \eqref{eq:pairing} takes a nonzero value on
$(f,g)$, then $g\circ f$ acts as the identity on $K_0(M_i)\cong\Z/2$, hence
is invertible, and $M_i$ is a direct summand of $T$. For $T=M_j$ with
$j\neq i$ this is impossible, since $M_j$ is indecomposable and not
isomorphic to $M_i$. For $T=M_j^\vee$ and $T=\one$ every value vanishes,
since $K_0(g\circ f)=K_0(g)\circ K_0(f)$ factors through
$K_0(M_j^\vee)=0$, respectively since $\Hom(M_i,\one)=K_0(M_i^\vee)=0$.
For $T=M_i$ the map $K_0\colon\End(M_i)\to\End(K_0(M_i))=\F_2$ is
surjective, and the pairing is the product of the two resulting linear
forms, so it has rank one.

Additivity follows from the block decomposition of the pairing for a
direct sum. For the bound, put $d(T)=\dim_{\F_2}\KU^0(T)[2]$, which is
finite since $\KU^0(T)$ is a direct summand of a finitely generated group,
and additive. By \eqref{eq:comparison} and \eqref{eq:Enriques-K} we have
$d(M_j)=1$. We argue by induction on $d(T)$. If all the pairings
\eqref{eq:pairing} vanish, there is nothing to prove. Otherwise
$T\cong M_j\oplus T'$ for some $j$, and $d(T')=d(T)-1$. By additivity and
the values computed above,
$\sum_i\mu_i(T)=1+\sum_i\mu_i(T')\le1+d(T')=d(T)$. This argument requires
no finiteness assumption on the groups of algebraic correspondences.
\end{proof}

\subsection{Right adjoints}
For smooth projective varieties $X$ and $Y$ and $a\in K_0(X\times Y)$ put
\begin{equation}\label{eq:right-adjoint}
 a^{\mathrm R}=\bigl(a^\vee\cdot p_X^*[\omega_X[\dim X]]\bigr)^t
 \in K_0(Y\times X),
\end{equation}
where the formula is applied componentwise. This is the class of the
kernel of the right adjoint of the Fourier--Mukai functor with kernel $a$.
The operation $a\mapsto a^{\mathrm R}$ respects the additive relations by
duality and reverses composition by adjunction, and
$[\cO_{\Delta_X}]^{\mathrm R}=[\cO_{\Delta_X}]$. Hence it defines a
contravariant additive functor $T\mapsto T^{\mathrm R}$ on $\KM$, fixing
$\hK(X)$; left adjoints give an inverse. For a surface $S$ and
$a\in F^2K_0(S\times S)$ we have $a^{\mathrm R}=\Dual(a)^t$, so
$\sigma(a^{\mathrm R})=\sigma(a)^t$ by the computation in the proof of
Theorem~\ref{thm:main}. Hence for an object $M$ of $\KMtors$, the object
$M^{\mathrm R}$ lies in $\KMtors$ and has the same symbol as $M^\vee$. By
Proposition~\ref{prop:symbol} we obtain $M^{\mathrm R}\cong M^\vee$; in
particular $M_i^{\mathrm R}\cong M_i^\vee$.

The functor extends to $\NChow(\C)$. Between smooth proper dg categories a
perfect bimodule defines a functor whose right adjoint is again given by a
perfect bimodule, obtained by derived duality over the target. Properness
makes the values of this bimodule perfect over $\C$, and smoothness
promotes pointwise perfectness to perfectness of the bimodule. This
operation is exact, contravariant, and reverses composition. Thus it passes
to the Grothendieck groups of bimodules and then to the idempotent
completion, and on varieties it is given by \eqref{eq:right-adjoint} by
Grothendieck duality. It fixes the objects $U(\cA)$ before idempotent
completion. Hence $T^{\mathrm R}\cong T$ for every object $T$ of $\KM$
which is isomorphic in $\NChow(\C)$ to the motive of a smooth proper dg
category, in particular for $T=U(\cA)$ with $\cA$ admissible.

\begin{proof}[Proof of Theorem~\ref{thm:Enriques}]
The objects $M_i$ were constructed in Section~\ref{subsec:Chow-input},
where we also showed that they have the stated properties except the last
one. By Lemma~\ref{lem:multiplicity}, the rule
\[
 [T]\longmapsto\bigl(\mu_i(T)-\mu_i(T^{\mathrm R})\bigr)_{i\in I}
\]
defines a homomorphism from $\Ksplit$ to $\bigoplus_{i\in I}\Z$. It
vanishes on $\Kadm$, since $U(\cA)^{\mathrm R}\cong U(\cA)$, and it sends
$[M_j]$ to $e_j$, since $M_j^{\mathrm R}\cong M_j^\vee$. This gives the
required splitting. The same argument applies if $\Kadm$ is enlarged to
the subgroup generated by the classes of all objects of $\KM$ that are
isomorphic in $\NChow(\C)$ to motives of smooth proper dg categories.
\end{proof}

\subsection{Classes of varieties}

\begin{proof}[Proof of Corollary~\ref{cor:varieties}]
By the presentation of Bittner \cite{Bi} and the formulas for blowups and
projective bundles \cite{Or}, the assignment $[X]\mapsto[\hK(X)]$ for
smooth projective $X$ extends to a ring homomorphism from
$K_0(\mathrm{Var}_\C)$ to $\Ksplit$. It sends $\mathbb{L}=[\mathbb{P}^1]-1$
to $2[\one]-[\one]=[\one]$, hence factors through
$K_0(\mathrm{Var}_\C)/(\mathbb{L}-1)$.

We claim that
\[
 \hK(S_i)\cong\one^{\oplus12}\oplus M_i\oplus M_i^\vee.
\]
The decomposition of $\mathfrak h(S_i)$ in Section~\ref{subsec:Chow-input}
together with $\mathfrak t(S_i)=\mathfrak t^2(S_i)\oplus\mathfrak t^3(S_i)$
is given by a complete family of orthogonal idempotents in
$\CH^2(S_i\times S_i)$. Since $\sigma\colon F^2K_0(S_i\times S_i)\to
\CH^2(S_i\times S_i)$ is a surjective ring homomorphism with nilpotent
kernel, this family lifts to a complete family of orthogonal idempotents
in $F^2K_0(S_i\times S_i)$, by lifting one idempotent at a time in the
complementary corner. A projector onto a Tate summand has the form
$\alpha\boxtimes\beta$ with $\alpha\in\CH^r(S_i)$, $\beta\in\CH^{2-r}(S_i)$
and $\deg(\alpha\cdot\beta)=1$. Lifting $\alpha$ and $\beta$ to $F^r$ and
$F^{2-r}$ separately gives an idempotent $\tilde\alpha\boxtimes\tilde\beta$
whose image is isomorphic to $\one$, since
$\chi(\tilde\alpha\cdot\tilde\beta)=\deg(\alpha\cdot\beta)=1$. Two lifts of
the same idempotent are conjugate, by the element $s$ in the proof of
Theorem~\ref{thm:main}, now formed in $F^2K_0(S_i\times S_i)$ modulo the
nilpotent ideal $F^3$. Hence the lifted Tate summands are isomorphic to
$\one$, and by Proposition~\ref{prop:symbol} the lifts of
$\mathfrak t^2(S_i)$ and $\mathfrak t^3(S_i)$ are isomorphic to $M_i$ and
$M_i^\vee$. This proves the claim.

By Lemma~\ref{lem:multiplicity}, we have $\mu_i(\hK(S_j))=\delta_{ij}$. Hence
the composite of the homomorphism above with $(\mu_i)_{i\neq i_0}$ sends
$[S_j]-[S_{i_0}]$ to $e_j$ for $j\neq i_0$, and it is a left inverse of the
map from $\bigoplus_{j\neq i_0}\Z$ given by these differences. Finally,
after rationalizing the groups of correspondences, both torsion summands
disappear, and the rational K-motive of every $S_i$ is $\one^{\oplus12}$.
\end{proof}

\appendix

\section{A uniform nilpotence bound for surfaces}\label{app:nilpotence}

The lift in Lemma~\ref{lem:finite-coefficients} also has an arithmetic
application. Diaz \cite[Conjecture 0.2 and Theorem 0.2]{Di} asked about
the nilpotence of torsion correspondences whose geometric cycle class
vanishes modulo their annihilator, and proved the case of surfaces for
powers of all but finitely many primes. The argument below combines the
lift with finite coefficients and the Hochschild--Serre filtration, in
the spirit of Rosenschon and Sawant \cite[\S3]{RS}. Closely related
results of Schreieder \cite[Corollaries 9.7 and 9.8]{Sc} give the exponent
ten for an action on torsion cycles of codimension two and the exponent
eleven for a correspondence on a surface under geometric cohomological
hypotheses. In fact, if $n\alpha=0$ and the geometric class of $\alpha$
vanishes modulo $n$, then for each prime $\ell$ dividing $n$ its integral
geometric $\ell$-adic class is divisible by $\ell^{v_\ell(n)}$ and
annihilated by the same integer. The geometric class of $\alpha\circ\alpha$
then vanishes, so qualitative nilpotence also follows from the result of
Schreieder. We keep finite coefficients in order to obtain a bound for
products of different correspondences.

We use the following elementary fact. Let $G$ be a profinite group, let
$K$ be a bounded below complex of discrete $G$-modules, and let $F^a$ be
the image of $H^m(G,\tau_{\le m-a}K)\to H^m(G,K)$. If a morphism
$\varphi\colon K\to K$ in the derived category induces zero on all
cohomology groups of $K$, then $\varphi(F^a)\subset F^{a+1}$. Indeed, the
composite $\tau_{\le b}K\to K\xrightarrow{\varphi}K\to\tau_{\ge b}K$ is
determined by the map induced on $H^b(K)$, which is zero. Hence the
composite of $\varphi$ with $\tau_{\le b}K\to K$ factors through
$\tau_{\le b-1}K$.

\begin{theorem}\label{thm:nilpotence}
Let $X$ be a smooth projective geometrically integral surface over a
perfect field $k$, and let $n\ge2$ be an integer invertible in $k$. Fix a
separable closure $\bar k$ of $k$, and let $I_n$ be the kernel of the
geometric cycle class map
\[
 \CH^2(X\times_kX)[n]\longrightarrow
 H^4_{\mathrm{et}}\bigl((X\times_kX)_{\bar k},\mu_n^{\otimes2}\bigr).
\]
Then $I_n$ is a two-sided ideal of the ring of integral Chow
correspondences on $X$, and $I_n^5=0$. More precisely, if
$\alpha\in\CH^2(X\times_kX)[n]$ and the four classes
$\gamma_1,\dots,\gamma_4\in\CH^2(X\times_kX)$ have zero geometric class
modulo $n$, then
\[
 \gamma_4\circ\gamma_3\circ\gamma_2\circ\gamma_1\circ\alpha=0.
\]
There is no assumption on the cycle class of $\alpha$. Three such factors
suffice if $X$ has a zero-cycle of degree prime to $n$, and one suffices
if $k$ is separably closed.
\end{theorem}

\begin{proof}
The set $I_n$ is a two-sided ideal, since the geometric class of a
composite is the composite of the geometric classes. Lift $\alpha$ to $u$
as in Lemma~\ref{lem:finite-coefficients}(a), with $V=X\times_kX$. The
correspondence $\Delta_X\boxtimes\gamma_i$ acts on $\CH^2(X\times_kX)$ by
left composition with $\gamma_i$, and on
$H^3_{\mathrm{et}}(X\times_kX,\mu_n^{\otimes2})$ compatibly with the
realization. We view
$R\Gamma((X\times_kX)_{\bar k},\mu_n^{\otimes2})$ as a complex of discrete
$\mathrm{Gal}(\bar k/k)$-modules, so that the Hochschild--Serre spectral
sequence
\[
 E_2^{a,b}=H^a\bigl(k,H^b_{\mathrm{et}}((X\times_kX)_{\bar k},
 \mu_n^{\otimes2})\bigr)\Longrightarrow
 H^{a+b}_{\mathrm{et}}(X\times_kX,\mu_n^{\otimes2})
\]
induces the filtration $F^a$ above. The action of
$\Delta_X\boxtimes\gamma_i$ on $H^*_{\mathrm{et}}(X\times_kX,\mu_n^{\otimes2})$
is induced by an endomorphism of this complex in the derived category of
discrete Galois modules, obtained from pullback, the cup product with the cycle
class over $k$, and the trace map for proper pushforward. Its effect on
the cohomology groups of this complex is the action on geometric
cohomology, which
is zero since the geometric cycle class of $\gamma_i$ vanishes modulo $n$.
By the fact above, each $\gamma_i$ raises the filtration on
$H^3_{\mathrm{et}}(X\times_kX,\mu_n^{\otimes2})$ by at least one. In total
degree three we have $F^4=0$, since the complex is concentrated in
nonnegative degrees; this holds even if $k$ has unbounded cohomological dimension.
Thus the composite of the four actions kills the realization of $u$, and
Lemma~\ref{lem:finite-coefficients}(c) proves the formula.

After three factors the realization of the transformed lift lies in $F^3$,
which is the image of $H^3(k,\mu_n^{\otimes2})$ under pullback, since
$X\times_kX$ is geometrically connected. Let $v$ be an element of
$H^3(k,\mu_n^{\otimes2})$ whose pullback is this realization. Suppose that
$X$ has a zero-cycle of degree prime to $n$; then so does $X\times_kX$, by
exterior product, say $\sum_mc_m[y_m]$ with closed points $y_m$. Restrict
the transformed motivic lift to each point $y_m$, and take the sum of the
corestrictions weighted by $c_m$. Since $H^3_{\mathcal M}(F,\Z/n(2))=0$ for
every field $F$, the result vanishes; on the other hand, its realization
is $\deg(\sum_mc_m[y_m])\,v$. Hence $v=0$, the realization vanishes, and
Lemma~\ref{lem:finite-coefficients}(c) applies. If $k$ is separably closed,
then $F^1=0$, and one factor suffices.
\end{proof}

\begin{remark}
The exponent five bounds products of possibly different correspondences.
The argument uses the comparison of weight two in degree three. For
varieties of dimension $d>2$, the analogous group would lie in degree
$2d-1>d+1$, outside the range in which the realization from motivic
cohomology is injective.
\end{remark}

\begin{corollary}
Let $V$ be a smooth projective equidimensional scheme over a perfect field
$k$, and let $\ell$ be a prime invertible in $k$. Suppose that four
correspondences of degree zero on $V$ act by zero on
$H^b_{\mathrm{et}}(V_{\bar k},\Q_\ell/\Z_\ell(2))$ for $0\le b\le3$. Then
their composite acts by zero on $\CH^2(V)[\ell^\infty]$.
\end{corollary}

\begin{proof}
Take the filtered colimit of the lifts in
Lemma~\ref{lem:finite-coefficients} over $n=\ell^r$, with respect to the
inclusions of coefficients. The transition maps on the images of the
boundary maps are the inclusions of torsion subgroups, and we obtain an
injection and a surjection
\[
 H^3_{\mathrm{et}}(V,\Q_\ell/\Z_\ell(2))\hookleftarrow
 \varinjlim_rH^3_{\mathcal M}(V,\Z/\ell^r(2))\twoheadrightarrow
 \CH^2(V)[\ell^\infty],
\]
both compatible with the four actions. In total degree three, the
Hochschild--Serre spectral sequence of the left-hand group only involves
the rows $0\le b\le3$. Each action is zero on the associated graded, so
the composite of the four actions vanishes on the left-hand group, hence
on the right-hand group.
\end{proof}

For comparison with the ideal of classes vanishing after base change, the
same argument applies to products of five correspondences which
individually vanish over $\bar k$, once there is a common invertible
annihilator. We record the integral consequence in characteristic zero.

\begin{corollary}\label{cor:descent}
Let $X$ be a smooth projective geometrically integral surface over a field
$k$ of characteristic zero. Then the kernel of
\[
 K_0(X\times_kX)\longrightarrow K_0\bigl((X\times_kX)_{\bar k}\bigr)
\]
is a two-sided ideal for convolution whose fifteenth power vanishes. If
$k\subset\C$ and $\cA\subset\Perf(X)$ is a $k$-linear admissible
subcategory with $K_0(\cA_\C)=0$, then $U(\cA)=0$ over $k$. Consequently
$U(\cA_L)=0$ for every field extension $L$ of $k$.
\end{corollary}

\begin{proof}
Let $a$ be an element of the kernel. Its rank vanishes, and so does its
determinant, since the Picard group of a geometrically integral proper
variety injects into its geometric Picard group by Hilbert's Theorem 90.
Hence the kernel is contained in $F^2$, and the symbols of its elements
vanish after base change to $\bar k$. Any finite family of these Chow
classes vanishes over a common finite extension of $k$, so a transfer
argument gives a common annihilator $n$, and their geometric classes
vanish. By Theorem~\ref{thm:nilpotence}, the composite of five elements of
the kernel has zero symbol, that is, lies in $F^3$. Since the composite of
three elements of $F^3$ vanishes, the fifteenth power of the kernel
vanishes.

Let $P\in K_0(X\times_kX)$ be the projector onto $\cA$ given by the
inclusion and its right adjoint. After extension of scalars to $\C$ it
presents $U(\cA_\C)$, by base change of the semi-orthogonal decomposition.
Its class over $\C$ vanishes by Corollary~\ref{cor:phantom}. The map from
$K_0((X\times_kX)_{\bar k})$ to $K_0((X\times_kX)_\C)$ is injective: a class
vanishing over $\C$ vanishes over a finitely generated $\bar k$-subalgebra
of $\C$, and specializing at a closed point shows that it vanishes over
$\bar k$. Hence $P$ is an idempotent in the kernel above, so $P=P^{15}=0$.
The last assertion follows by extension of scalars.
\end{proof}


\begin{thebibliography}{BGKS}

\bibitem[AE]{AE}
N.~Addington and E.~Elmanto,
\emph{The Lichtenbaum--Quillen dimension of complex varieties},
preprint, \href{https://arxiv.org/abs/2312.06930}{arXiv:2312.06930}.

\bibitem[At]{At}
M.~F.~Atiyah,
\emph{Vector bundles and the K\"unneth formula},
Topology \textbf{1} (1962), 245--248.

\bibitem[Bi]{Bi}
F.~Bittner,
\emph{The universal Euler characteristic for varieties of characteristic
zero},
Compos. Math. \textbf{140} (2004), 1011--1032.

\bibitem[Bl]{Bl}
A.~Blanc,
\emph{Topological K-theory of complex noncommutative spaces},
Compos. Math. \textbf{152} (2016), 489--555.

\bibitem[BKL]{BKL}
S.~Bloch, A.~Kas and D.~Lieberman,
\emph{Zero cycles on surfaces with $p_g=0$},
Compos. Math. \textbf{33} (1976), 135--145.

\bibitem[BGS]{BGS}
C.~B\"ohning, H.-C.~Graf von Bothmer and P.~Sosna,
\emph{On the derived category of the classical Godeaux surface},
Adv. Math. \textbf{243} (2013), 203--231,
\href{https://arxiv.org/abs/1206.1830}{arXiv:1206.1830}.

\bibitem[BGKS]{BGKS}
C.~B\"ohning, H.-C.~Graf von Bothmer, L.~Katzarkov and P.~Sosna,
\emph{Determinantal Barlow surfaces and phantom categories},
J. Eur. Math. Soc. \textbf{17} (2015), 1569--1592.

\bibitem[BLL]{BLL}
A.~I.~Bondal, M.~Larsen and V.~A.~Lunts,
\emph{Grothendieck ring of pretriangulated categories},
Int. Math. Res. Not. \textbf{2004}, no.~29, 1461--1495.

\bibitem[Di]{Di}
H.~A.~Diaz,
\emph{Some nilpotence theorems for algebraic cycles},
preprint, \href{https://arxiv.org/abs/1708.05731}{arXiv:1708.05731}.

\bibitem[Fu]{Fu}
W.~Fulton,
\emph{Intersection theory}, second edition,
Ergeb. Math. Grenzgeb. (3) \textbf{2}, Springer, 1998.

\bibitem[GO]{GO}
S.~Gorchinskiy and D.~Orlov,
\emph{Geometric phantom categories},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{117} (2013), 329--349.

\bibitem[HN]{HN}
J.~Huryn and W.~C.~Newman,
\emph{On the torsion in the Chow motive of an Enriques surface},
preprint, \href{https://arxiv.org/abs/2609.04360}{arXiv:2609.04360v1}.

\bibitem[Ka]{Ka}
B.~Kahn,
\emph{Torsion order of smooth projective surfaces},
Comment. Math. Helv. \textbf{92} (2017), 839--857.

\bibitem[Kr]{Kr}
J.~Krah,
\emph{A phantom on a rational surface},
Invent. Math. \textbf{235} (2024), 1009--1018.

\bibitem[Ma]{Ma}
K.~Matsumoto,
\emph{A criterion for phantomness of dg-categories},
preprint, \href{https://arxiv.org/abs/2603.28111}{arXiv:2603.28111}.

\bibitem[Or]{Or}
D.~Orlov,
\emph{Projective bundles, monoidal transformations, and derived categories
of coherent sheaves},
Russian Acad. Sci. Izv. Math. \textbf{41} (1993), 133--141.

\bibitem[RS]{RS}
A.~Rosenschon and A.~Sawant,
\emph{Rost nilpotence and \'etale motivic cohomology},
preprint, \href{https://arxiv.org/abs/1706.06386}{arXiv:1706.06386}.

\bibitem[Sc]{Sc}
S.~Schreieder,
\emph{Refined unramified cohomology of schemes},
preprint, \href{https://arxiv.org/abs/2010.05814}{arXiv:2010.05814}.

\bibitem[So]{So}
P.~Sosna,
\emph{Some remarks on phantom categories and motives},
Bull. Belg. Math. Soc. Simon Stevin \textbf{27} (2020), 337--352,
\href{https://arxiv.org/abs/1511.07711}{arXiv:1511.07711}. We refer to
the numbering of the arXiv version.

\bibitem[Ta]{Ta}
G.~Tabuada,
\emph{Noncommutative motives},
Univ. Lecture Ser. \textbf{63}, Amer. Math. Soc., 2015.

\bibitem[Vo]{Vo}
V.~Voevodsky,
\emph{On motivic cohomology with $\Z/l$-coefficients},
Ann. of Math. (2) \textbf{174} (2011), 401--438.

\end{thebibliography}
\end{document}